\documentclass[11pt,reqno]{amsart}
\usepackage[margin=29mm,top=27mm,bottom=29mm,a4paper]{geometry}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={An exponential height bound for the lonely runner conjecture},pdfauthor={Zhonghan Wang}}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\sect}[1]{\S\ref{sec:#1}}

\begin{document}
\title[An exponential height bound for lonely runners]{An exponential height bound for the lonely runner conjecture}
\author{Zhonghan Wang}
\date{December 25, 2026}
\thanks{ORCID \href{https://orcid.org/0009-0005-0318-3804}{0009-0005-0318-3804}. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{abstract}
For a set of $k$ distinct positive integer speeds, we bound the largest speed divided by their greatest common divisor by $\exp(Ck)$ whenever the maximum simultaneous distance from the integers is at most $1/(k+1)$ and the lonely runner conjecture holds at all smaller counts. The same absolute constant works under two local hypotheses on proper sublists and rational planes through the speed vector. In particular the bound applies to every primitive counterexample at the first failing count and also covers equality. The proof first locates a strict majority of the speeds in a progression of bounded rank and subexponential side lengths after a common dilation. A second argument transfers a probability measure from the space of generators to the original orbit. Its period can be kept exponentially bounded even when the denominators of the individual forms have a much larger common multiple.
\end{abstract}
\maketitle
\section{Introduction}
Write $\|x\|=\operatorname{dist}(x,\mathbb Z)$. For $k$ distinct positive integer speeds $V=\{v_1,\ldots,v_k\}$ put
\[
  M(V)=\max_{0\le t\le1}\min_{v\in V}\|tv\|,
  \qquad B(V)=\frac{\max V}{\gcd(V)},\qquad n=k+1 .
\]
The stationary runner is included in $n$. All runners start at the same point. The integer form of the lonely runner conjecture asks whether $M(V)\ge 1/n$. The consecutive speeds attain equality: use $t=1/n$ for the lower bound and two adjacent points among $0,t,\ldots,kt$ on the circle for the upper bound. We retain equality throughout the reduction.

\begin{theorem}\label{th:main}
There is an absolute constant $C$ with the following property. Suppose the conjecture holds for all sets of fewer than $k$ positive integer speeds. Then for every $V$ of size $k$,
\[
                  M(V)\le \frac1{k+1}\quad\Longrightarrow\quad
                  B(V)\le \exp(Ck).
\]
\end{theorem}

In fact the proof gives a local version for every $k$. It suffices to assume success at the respective smaller counts for all nonempty proper sublists (that is, radius $1/(|W|+1)$ for a sublist $W$), and the existence on every rational two-plane through the origin containing the velocity vector of a point with all coordinates at distance at least $1/k$ from the integers. Section~\ref{sec:78} shows why both conditions follow from the hypothesis of Theorem~\ref{th:main}.

In particular, at the first failing count the bound applies to every counterexample after division by its common divisor. For a target count $K$, it suffices to check primitive sets at counts $k\le K$ with maximum at most $\exp(Ck)$. We give no practical numerical value for $C$. The theorem does not settle the conjecture inside the bounded region.

\subsection{Comparison with finite reductions}
Tao gave a finite reduction by bounding the speeds \cite{Tao}. Giri and Kravitz used the geometry of subtori and observed finiteness also at equality under the smaller-count hypothesis \cite[Section 7]{GK}. Malikiosis, Santos and Schymura \cite{MSS} treated a stronger quantity for a primitive vector, the sum
\[
              H(V)=\sum_{\varnothing\ne I\subseteq V}\gcd(I).
\]
Pezzullo \cite{Pez} gave $H(V)<(e\sqrt{20/\pi}\,k)^{k-1}$ for primitive first counterexamples. For primitive $V$, the singleton terms give $B(V)\le H(V)$, and $H(V)\le (2^k-1)B(V)$. Thus Theorem~\ref{th:main} gives $H(V)\le \exp((C+\log 2)k)$ as well.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Source & Upper bound on $\log H(V)$ at first failure\\
\midrule
Malikiosis, Santos and Schymura \cite{MSS} & $2k\log k+O(k)$\\
Pezzullo \cite{Pez} & $k\log k+O(k)$\\
Theorem~\ref{th:main} & $O(k)$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The obstruction and the two steps of the proof}
For any sublist $U$ use the original radius and write
\[
 g_n(U)=\Pr_{t\in\mathbb R/\mathbb Z}\{\|ut\|>1/n\ \text{for every }u\in U\}.
\]
All circle measures are normalized. By continuity, $M(V)\le 1/n$ is equivalent to $g_n(V)=0$. A time at which only equality is attained need not give positive measure. We call a sequence with $g_n(V)\to0$ a near cover, referring to the union of the forbidden intervals in time.

\begin{prop}[Structure of a near cover]\label{p:core}
There are absolute constants $\xi>0$ and $d_0$ such that along any sequence of near covers with $|V|\le n$ and $n\to\infty$, for all sufficiently large $n$ there are at least $(1/2+\xi)n$ speeds of the form
\[
                 v_i=z_i\cdot c,\qquad z_i\in\mathbb Z^d,\quad
                 c\in\mathbb Q^d,\quad 1\le d\le d_0,\quad
                 \max_i |z_i|\le T_0,\qquad \log T_0=o(n).
\]
Here and below $|z|$ for a vector denotes the maximum norm.
\end{prop}

\begin{prop}[Height from a majority]\label{p:lift}
Fix $0<\xi<1/4$ and $d\ge1$. Under the hypotheses of Theorem~\ref{th:main}, assume $M(V)\le1/n$ and that at least $(1/2+\xi)n$ speeds have the displayed representation with $T_0\ge1$, without any growth restriction on $T_0$. Then for sufficiently large $n$,
\[
                  \log B(V)\ll_{\xi,d} n+\log T_0 .
\]
\end{prop}

The first proposition concerns measure and requires no smaller-count assumption. Sections~\ref{sec:3} and~\ref{sec:5} show that a list just above half size leaves a positive proportion uncovered, and that an invariant set of positive measure survives the addition of a half-list of large orders. Sections~\ref{sec:67}--\ref{sec:70} produce a short rational representation. The key issue is that a probability estimate for independent labels can fail on dependent tuples. We select active hits and bound the losses from such tuples by extracting many short three-term relations. Section~\ref{sec:71} then uses the invariant-set estimate to clear the denominators.

The second proposition needs strict success at the original radius. It is not enough to replace the orbit by a higher-dimensional torus up to a small error in measure. Instead, Sections~\ref{sec:75}--\ref{sec:77} build a density with a controlled period and compare one forbidden interval at a time. A short relation either reduces the dimension or shows that an omitted label was already representable. Section~\ref{sec:78} finishes the proof. Equation tags and auxiliary parameters are local to each section.

\section{Transitions between forbidden intervals}\label{sec:3}
The following estimate controls the rate at which one forbidden interval can replace another. The valuation argument is motivated by the large-gcd method in Hu and Jing \cite[Section 6]{HJ}. We give a proof since we need the estimate for averages over short displacements.
\subsection{A graph lemma}

Here and throughout this note $n$ is a positive integer. Let $\lambda\to0$, $n\to\infty$, $n^{-1/2}\le\lambda$, and write $L=1+\log(1/\lambda)$. Let $X,Y$ be nonempty finite sets of positive rationals, allowing the two vertex classes to overlap. Let $A_0=|X|, B_0=|Y|$. Take positive real bounds $P_0,Q_0$ with
\[
B_0\ge n/L^C,\qquad P_0 Q_0\le L^C A_0B_0.
\]
Fix constants $C,H\ge1$. Each edge has reduced ratio $x/y=a/b$ with $a\le P_0$, $b\le Q_0$, and
\[
|a+b-nd|\le H\lambda n \quad\text{for some }1\le d\le H,\quad d\in\mathbb Z.
\]
\emph{Claim.} The edge density is less than $L^{-C}$ once $\lambda$ is sufficiently small (depending only on $C,H$). In particular the conclusion tolerates any fixed powers of the logarithm in these hypotheses.

\subsubsection{Removing cancellations}

Assume density at least $L^{-C}$. We will pass to a subgraph. Whenever a prime $p$ is processed, restrict the two sides to one valuation slice each, say $i,j$ with an edge between them, and divide the $x$'s by $p^i$ and the $y$'s by $p^j$. Divide the current numerator bound $P$ by $p^{(i-j)_+}$, and $Q$ by $p^{(j-i)_+}$. Each prime may be processed at most once. At any stage original edge labels are $a=c a'$, $b=e b'$, where $a'/b'$ is the current reduced ratio, and $c=P_0/P$, $e=Q_0/Q$ are fixed positive integers. Edges are always inherited. Set
\[
q=5/2,\quad \sigma=1/20,\quad r=1-(1+\sigma)/q=29/50.
\]
Choose a sufficiently large fixed integer $p_0$, and a fixed $K>(1+2/(2^{1/q}-1))^q$. Among the finitely many possible states (only primes occurring in initial vertices or $\le p_0$ need be processed), maximise
\[
\mathcal F= \rho^q\,\frac{AB}{PQ}
       \left(\frac{AB}{A_0B_0}\right)^\sigma K^{-s},
\]
where $A,B$ are current vertex counts, $\rho$ is current edge density, and $s$ counts \emph{unprocessed} primes $\le p_0$. The initial value is $\gg L^{-C(q+1)}$.

For an unprocessed prime, let $\alpha_i,\beta_j$ be the vertex proportions and $\pi_{ij}$ the proportions of edges between the corresponding slices. Maximality gives
\[
\pi_{ij}\le K^{-\mathbf1_{p\le p_0}/q}(\alpha_i\beta_j)^r z^{|i-j|},\qquad z=p^{-1/q}.
\]
Indeed the conditional density is $\rho\pi_{ij}/(\alpha_i\beta_j)$. For fixed $i-j$ the sum of $(\alpha_i\beta_j)^r$ is at most 1 by Cauchy--Schwarz since $2r>1$. Hence every small prime was processed. For the large primes the off-diagonal mass is at most $2z/(1-z)$. The diagonal bound
\[
1-O(z)\le\sum_i(\alpha_i\beta_i)^r
 \le\big(\max\alpha_i\,\max\beta_i\big)^{r-1/2}
\]
implies both classes have a slice of mass $1-O(z)$. Their indices agree for sufficiently large $p_0$, since otherwise the diagonal sum is $O(z^r)$ by separating one main index and applying Cauchy--Schwarz to the remaining indices. Call this index $i_p$. Put $w=\max(1-\alpha_{i_p},1-\beta_{i_p})$. The mass of edges with both indices off $i_p$ is $O(w^{2r})$ by the same fixed-difference estimate, and edges with just one off have mass $O(zw^r)$ by the geometric series. Thus
\[
1\le (1-w)^r+O(w^{2r}+zw^r),\qquad
 w\ll z^{1/(1-r)}=p^{-1/(1+\sigma)}.
\]
Here $w=O(z)$ first allows absorption of the $w^{2r}$ error into $r w$. Discard edges with both indices off $i_p$ for any large unprocessed prime. Their total proportion is at most a constant times $\sum_{p>p_0}p^{-2r/(1+\sigma)}$, which is below $1/2$ by taking $p_0$ large. Here the constants in the large-prime estimates involve only $q,\sigma$: the factor $K$ cancels for $p>p_0$. In detail, fix $q,\sigma,K$ first. Choose an absolute $p_0$ above the absorption threshold so that the resulting bound for the discarded proportion is below $1/2$. Only then let $\lambda$ tend to zero. The initial factor $K^{-\#\{p\le p_0\}}$ is now a fixed positive constant. No limit in $p_0$ is needed.

Divide both vertex sets by the common rational $\prod p^{i_p}$ (over unprocessed primes with $i_p\ne0$). Each remaining edge has at least one endpoint of valuation zero at each prime. Writing the vertices in lowest terms $x=x_1/x_2$, $y=y_1/y_2$, we therefore have exactly
\[
a=c x_1 y_2,\qquad b=e x_2 y_1.
\]
The maps to the pairs of positive integers on each side are injective.

\subsubsection{Size of the extracted graph}

Use dyadic boxes $2^i\le x_1<2^{i+1}$, $2^j\le x_2<2^{j+1}$ and $2^l\le y_2<2^{l+1}$, $2^m\le y_1<2^{m+1}$. Let their proportions be $\alpha_{ij},\beta_{lm}$, now referring to boxes. For each surviving edge the two integer deficits
\[
h=\lfloor\log_2 P\rfloor-i-l,\quad f=\lfloor\log_2 Q\rfloor-j-m
\]
are nonnegative. For fixed $h,f$ the boxes are paired one-to-one, with
$\alpha_{ij}\beta_{lm}\le 2^{-h-f}PQ/(AB)$ by counting integer pairs in each box. Since the sum of $\sqrt{\alpha_{ij}\beta_{lm}}$ over paired boxes is at most 1, the density of surviving edges with these deficits is at most $2^{-(h+f)/2}\sqrt{PQ/(AB)}$. Summing, $\rho\ll\sqrt{PQ/(AB)}$. This proves $\rho^2 AB/(PQ)\ll1$ and
\[
L^{-C(q+1)}\ll\mathcal F\ll
 \rho^{q-2}(AB/(A_0B_0))^\sigma .
\]
In particular $\rho^{-1}, A_0/A, B_0/B$ are all $O(L^{C'})$ for a fixed $C'$; also $PQ/(AB)\ll L^{C'+C}$ after enlarging $C'$ as necessary. These conclusions only used the ratio bounds, without the strip restriction.

\subsubsection{Using the strip}

In a fixed pair of boxes and for a fixed $x$, let $U=2^l$, $V=2^m$. For an edge,
\[
|c x_1 y_2+e x_2 y_1-nd|\le H\lambda n.
\]
For small enough $\lambda$ at least one of $c x_1 U,e x_2 V$ is $\ge n/8$. Suppose the first is. If $U\ge\lambda^{-1/2}$, for each $y_1$ the number of choices for $y_2$ is $O_H(1+\lambda U)$, hence the number of pairs is $O_H(\sqrt\lambda UV)$. If $U<\lambda^{-1/2}$, first fix $y_2$ and use $e x_2\ge1$. The count is $O_H(\lambda^{-1/2}(1+\lambda n))=O_H(\sqrt\lambda n)$. Interchanging the two coordinates proves the same bound in the other case. Thus the density from this box pair is at most
\[
\min\left(\alpha_{ij}\beta_{lm},\
 C_H\sqrt\lambda\,\frac{2^{i+j+l+m}}{AB}+
 C_H\sqrt\lambda\,\frac nB\alpha_{ij}\right).
\]
For fixed deficits use $\min(M,S+T')\le\sqrt{MS}+T'$ for nonnegative inputs. Bound the first term inside the sum by taking the geometric mean with $\alpha_{ij}\beta_{lm}$, and sum the second term directly. This gives
\[
O_H\left(\lambda^{1/4} 2^{-(h+f)/2}\sqrt{PQ/(AB)}
             +\sqrt\lambda\, n/B\right).
\]
For $h+f>L$ use the previous geometric tail. Over all deficits the density is at most
\[
O_H\left((\lambda^{1/4}+(1+L)2^{-L/2})\sqrt{PQ/(AB)}
                +(1+L)^2\sqrt\lambda\, n/B\right).
\]
This is smaller than any fixed negative power of $L$. At least half of $\rho$ survived, a contradiction. This proves the claim.

\subsection{A uniform sum}

Let $U$ contain at most $n$ distinct positive integers, $D>0$ and
\[
T=\sum_{u\in U}\min(1,Du),\qquad \lambda=T/n,\quad n^{-1/2}\le\lambda=o(1).
\]
For each ordered pair $u\ge v$ let $g=(u,v)$, $a=u/g$, $b=v/g$, $A=Du$, $B=Dv$, $w_u=\min(1,A)$. Then uniformly
\[
\sum_{u\ge v}\frac{w_u}{a\max(1,B)}
 \mathbf1_{\{\exists d\in\mathbb Z_{\ge1}: |a+b-nd|\le aB\}}=o(T). \tag{1}
\]
Indeed $n\le a(2+B)$ on this event, so the summand is at most $3w_u/n$. If the sum were $\ge\delta T$ along a subsequence, take a large fixed $R$ and small fixed $\eta>0$, depending only on $\delta$. Discard $B>R\lambda$ (at most $n/R$ choices of $v$, hence cost $\le3T/R$), $a>Rn$ (cost $\le T/R$), and $w_u<\eta\lambda$ (cost $\le3\eta T$). Partition the remaining $u$ by $w_u\in[w_0,2w_0)$ into $O_\eta(L)$ classes. One class $X$ contributes $\gg_\delta T/L$. Put $Y=U$ padded to size $n$ by isolated rationals. Each summand is $\le6w_0/n$, so $|X|\gg_\delta T/(w_0L)$ and the contributing edges between $X$ and $Y$ have density $\gg_\delta1/L$, since $|X|w_0\le T$. But
\[
a\le Rn,\quad b=aB/A\le R^2 n\lambda/w_0,\quad
 |a+b-nd|\le R^2\lambda n,\qquad 1\le d\le 3R
\]
for sufficiently small $\lambda$. The graph lemma applies with $P_0=Rn$, $Q_0=R^2 n\lambda/w_0$, $P_0Q_0/(|X|n)\ll_\delta L$. This contradiction proves (1).

\subsection{A transition estimate on the circle of length n}

Take $x$ uniform modulo $n$ and $h$ uniform on $[0,D]$, independently. The open bad intervals of speed $u$ on the line are $|ux-nj|<1$ for $j\in\mathbb Z$. For fixed $0<c<1$, mark an old interval if
\[
1-\min(1,cDu)<ux-nj<1.
\]
Let $C(x,h)$ count ordered pairs consisting of a marked interval and an interval covering $x+h$ but not $x$. The second interval may have the same speed. Then
\[
\mathbb E C(x,h)=o(T/n). \tag{2}
\]
The estimate holds uniformly in $c$ and in all choices of the speeds above. To prove it, for an old $u,j$ and a new $v,l$, we must have a.e.
\[
1<nl-vx<1+Dv,\qquad
 nd=b(ux-nj)+a(nl-vx),\quad d=al-bj\ge1,
\]
where now $a=u/g$, $b=v/g$ without ordering. Thus $|nd-(a+b)|\le Dgab$. For fixed $d$ all integer solutions have the form $(j_0+az,l_0+bz)$, $z\in\mathbb Z$, so the old marks repeat with period $n/g$, of length at most $\min(D,1/u)$. Their total measure on a period of length $n$ is at most $g D/\max(1,Du)$. For each such $x$ the chance of hitting the specified new interval is at most $\min(1,2/(Dv))\le2/\max(1,Dv)$. There are at most $2Dgab/n+\mathbf1_{\{\exists d\in\mathbb Z_{\ge1}:|nd-a-b|\le Dgab\}}$ choices of $d$. Consequently
\[
\mathbb E C\le 4 T^2/n^2+
 \frac2n\sum_{u,v}
 \frac{Dg}{\max(1,Du)\max(1,Dv)}
 \mathbf1_{\{\exists d\in\mathbb Z_{\ge1}: |nd-a-b|\le Dgab\}} .
\]
The summand is symmetric, and for $u\ge v$ is exactly the summand of (1). This proves (2). The positive sign of the old phase excludes $d=0$. The release of the original lift of a very fast speed does not preclude that speed arriving on another lift, which is included here.

\subsection{A positive gap at half size}
\begin{lemma}\label{l:half}
There are absolute $\xi\in(0,1/4)$ and $\gamma>0$ such that $g_n(U)>\gamma$ whenever $|U|\le (1/2+\xi)n$ and $n$ is sufficiently large.
\end{lemma}
On the circle of length $n$ write $N(x)=\#\{u\in U:\|ux/n\|<1/n\}$, $H(x)=\mathbf1_{\{N(x)=0\}}$, and let $L_c(x)$ be the number of marks in the preceding subsection. At $cD\le h\le D$,
\[
L_c(x)\le N(x)-1+H(x)+H(x+h)+C(x,h) . \tag{3}
\]
Indeed, apart from the $N-1$ possible extra intervals, only the case where every interval at $x$ is marked needs consideration. Then they have all ended by $x+h$. If that time is covered, at least one new interval is present, and $C$ counts a transition. If it is not covered, $H(x+h)=1$. The $N=0$ case is immediate. All endpoints can be ignored in integrations.

First take \emph{any} sequence $|U|=n/2+o(n)$. It is impossible that $\int H=o(1)$. Otherwise choose $\lambda\to0$, $\lambda\ge n^{-1/2}$ so slowly that $\int H+\big|2|U|/n-1\big|=o(\lambda)$, and choose $D>0$ by continuity with $\sum\min(1,Du)=\lambda n$. The mean of $L_c$ is at least $c\lambda$. Average (3) with $c=1/2$ over uniform $x$ and $h\in[D/2,D]$. By (2) the right-hand side has mean $o(\lambda)$, a contradiction. Thus a fixed positive lower bound on uncovered measure holds whenever the size is at most $(1/2+\epsilon_0)n$ for some $\epsilon_0>0$ and $n$ sufficiently large. If uniform constants did not exist, take $\epsilon_0\to0$ along a violating sequence and use $1-2|U|/n\le\int H$ to obtain the hypotheses just excluded. This argument provides a qualitative alternative to the universal gap argument of Hu and Jing~\cite{HJ}.

\section{Survival on large-order fibres}\label{sec:5}
\begin{lemma}\label{l:fibre}
Let $n\to\infty$, $|U|\le n/2+o(n)$, and let $q$ be a positive integer. Suppose the orders $d_u=d_u(q)=q/\gcd(q,u)$ tend to infinity uniformly for $u\in U$. If $E_0$ is a measurable set invariant under translation by $1/q$ and its measure is bounded below by a positive constant, the same holds for
\[
 E_0\cap\{t:\|ut\|>1/n\ \text{for all }u\in U\}.
\]
\end{lemma}
The event $E_0$ may vary with $n$. In applications it will be the good set of previously considered speeds, all divisible by $q$. Endpoints have measure zero, so we may use open bad intervals here.
\subsection{The main fibre assertion under an additional condition}

Let $n\to\infty$, $q=q(n)$, and $|U|\le n/2+o(n)$. Suppose there is a real $P=P(n)\to\infty$, and for each prime $p\mid q$ an integer $b_p\ge1$ such that

\par\noindent$\bullet$\enspace $b_p=1$ for $p>P$, and $p^{b_p}\ge P^3$ for $p\le P$.
\par\noindent$\bullet$\enspace Each $d_u=d_u(q)>1$, and $p\mid d_u$ implies $p^{b_p}\mid d_u$.
\par\noindent$\bullet$\enspace Uniformly in $u$, $\sum_{p\mid d_u}p^{-b_p}=o(1)$.

For $\tau=qt\bmod 1$, the possible times $t=(\tau+j)/q$, $0\le j<q$, have equal weight. Write $\bar F(\tau)$ for the average of any function of $t$ over these lifts. Define
\[
N(t)=\sum_{u\in U}\mathbf1_{\{\|ut\|<1/n\}},\qquad H(t)=\mathbf1_{\{N(t)=0\}}.
\]
We claim for \emph{every} sequence $\xi\to0^+$,
\[
|\{\tau:\bar H(\tau)\le\xi\}|\longrightarrow0 . \tag{C}
\]
The assertion is immediate for empty $U$. Suppose otherwise there is a set $E$ of measure at least $\alpha>0$ with $\bar H\le\xi$. We will prove concentration of $\bar N$ and of its symmetrically shortened versions under this hypothesis and then use (2) of \sect{3} to contradict the hypothesis.

\subsection{Description of the bad lifts}

Write $a_u=u/\gcd(u,q)$, so $(a_u,d_u)=1$. Consider any radii $0\le z_u\le1$ in the scaled constraints $\|ut\|<z_u/n$. A failure on a lift is equivalent to
\[
|a_u\tau-l|<d_u z_u/n,\qquad j\equiv-l a_u^{-1}\pmod {d_u}
      \quad\text{for some }l\in\mathbb Z. \tag{1}
\]
For fixed $u$ different such $l$ give disjoint residues since $n>2$. Thus each occurrence has conditional weight $1/d_u$. We take $0\le\tau<1$; the integers $l$ in (1) are on the line, including those needed across a cut of the circle.

Call $d_u>n/2$ the large orders in the remainder of this argument. Write $F_{\rm large}$ for the sum of their conditional weights, counting occurrences with multiplicity. We first show
\[
\|F_{\rm large}-\mathbb E F_{\rm large}\|_2=o(1) \tag{2}
\]
uniformly in the radii. Orders $>Kn$ for a fixed $K>1$ contribute at most $1/K$ to the absolute deviation by counting integers in (1). For $n/2<d_u\le Kn$, each summand after centering is $1/d_u$ times a centered interval indicator on $a_u\tau\bmod1$, a.e. The covariance of two such indicators (before weighting) has absolute value at most $\gcd(a_u,a_v)/\max(a_u,a_v)$, by conditioning in both orders on the equally spaced preimages. The weights $w_a=\sum_{a_u=a,\ n/2<d_u\le Kn}1/d_u$ have sum at most 2 for large $n$ and maximum $o_K(1)$. Indeed for fixed $a$ the $d_u$ are distinct since $u=qa/d_u$. The allowed integers $d\le Kn$ have density tending to zero. For any fixed finite set of small primes $S$, they either avoid all primes in $S$ or are divisible by $p^{b_p}$ for some $p\in S$ dividing $q$ (eventually $P>\max S$). The latter costs at most $Kn |S|/P^3$ integers. The proportion of the former is at most $\prod_{p\in S}(1-1/p)+O_S(1/n)$ by the Chinese remainder theorem. The finite products can be made arbitrarily small by the divergence of the harmonic series and the Euler product. For each $a$ there are at most $J^2$ integers $a'$ with $\gcd(a,a')/\max(a,a')\ge1/J$, by counting reduced ratios. Consequently the variance of this intermediate part is $O(J^2\max w_a+1/J)$. Let $n\to\infty$, then $J,K\to\infty$, proving (2).

\subsection{Capping the contributions of the other orders}

For each $d_u\le n/2$ there is at most one integer $l$ in (1) a.e. Reduce $l/a_u=A/b$ on the line, with $b>0$. For all occurrences centered at this same rational number, the bad congruence is
\[
j\equiv-A b^{-1}\pmod {d_u}. \tag{3}
\]
The denominator is invertible because $b\mid a_u$. Put, for $r\ge0$,
\[
f_b(r)=\sum_{\substack{d_u\le n/2\\ b\mid a_u}}
          \frac{1}{d_u}\,\mathbf1_{\{r<d_u z_u/(na_u)\}} .
\]
This is the total weight for any reduced center $A/b$ at distance $r$ from $\tau$. It decreases with $r$ and is zero for $r\ge1/(2b)$. Set
\[
F_\eta(\tau)=
 \sum_{b\ge1}\ \sum_{(A,b)=1,\ A\in\mathbb Z}
           \min(\eta,f_b(|\tau-A/b|)),\qquad 0<\eta<1. \tag{4}
\]
The uncapped version is $F_\infty$. All sums for fixed $n$ and $\tau$ are finite. For the full radii $F_\infty+F_{\rm large}=\bar N$. For arbitrary radii their joint mean is $2\sum z_u/n\le1+o(1)$.

We claim
\[
\|F_\eta-\mathbb E F_\eta\|_2\ll\eta^{1/4}. \tag{5}
\]
At each level $0<s<\eta$ the centers with $f_b(|\tau-A/b|)>s$ are counted by the ordinary primitive approximation count, with interval radius $\psi_s(b)/b\le1/(2b)$, the same for each primitive numerator at a fixed denominator. Closed vs open endpoints affect a null set only. For $b=1$ the centers at both 0 and 1 are included when appropriate. The functions $\psi_s$ are finitely supported. For each such layer take a cutoff $Q$ containing its finite support. To meet the divergent-mean convention in \cite{KMY}, extend the function by $1/2$ at every denominator above $Q$. The mean diverges since $\varphi(q)/q\ge1/q$. This leaves the count and mean at $Q$ unchanged. Denote the count by $Z_s$ and its mean by $\Psi_s$. The uniform variance bound of \cite[Theorem 2 and the following remark]{KMY}, at exponent $\varepsilon=1/2$, gives
$\|Z_s-\Psi_s\|_2\ll\Psi_s^{1/2}+\Psi_s^{3/4}$. Integrate over $s$. Minkowski's and H\"older's inequalities with $\int_0^\eta\Psi_s\,ds=\mathbb E F_\eta\le2$ give (5). The crucial feature is that the bound is independent of the support of the denominator function and allows it to depend on $s,n$.

\subsection{Avoiding finitely many heavy centers}

For this section take the full radii. Restrict to $\tau$ where $\bar N\le B$ with $B$ fixed. There are at most $B/\eta$ centers in (4) with uncapped weight $>\eta$. Call these heavy and let $J$ be the event on a uniform lift $j\bmod q$ of avoiding all bad congruences at these centers. For fixed $B,\eta$ we have uniformly in such $\tau$
\[
\Pr(J)\ge \exp(-2B)-o(1). \tag{6}
\]
To see this, first give each heavy center a private independent copy of the uniform $j$, shared by all its congruences. For a given center the conditions (3) at each prime power are nested, since the rational center is fixed. The depths of coincidence with that center modulo powers of $p$ are independent over distinct primes, by the Chinese remainder theorem. Avoidance of each congruence is decreasing in these depths. Positive association for decreasing events in independent ordered variables follows by induction, conditioning on the last variable and using the one-variable covariance identity with an independent copy. Thus in the private model the avoidance probability is at least $\prod(1-1/d_u)$ over the listed occurrences, at least $\exp(-2B)$ since the sum of weights is $\le B$ and $1/d_u\le1/2$.

Replace the private copies by a shared coordinate one prime at a time. Condition on all other prime coordinates, whether private or already shared. If a bad congruence whose modulus is coprime to $p$ already holds, both conditional avoidance probabilities are zero. Otherwise all still possible bad conditions at each center amount to at most one class modulo $p^b$ for some $b\ge b_p$, by nesting. Sharing makes the union probability at most the sum of these probabilities. In the private model it is at least that sum minus $\binom{\lfloor B/\eta\rfloor}{2}p^{-2b_p}$ by independence and the first two inclusion--exclusion terms. This bounds the loss in avoidance at that prime. The total loss is $o(1)$ because
$\sum_{p\mid q} p^{-2b_p}\le P^{-5}+\sum_{j>P}j^{-2}=o(1)$, proving (6).

For any single bad condition $G$ in (1) of order $d$, including a large order, one has
\[
\Pr(G\mid J)\le (1+o(1))\Pr(G) . \tag{7}
\]
Drop temporarily every heavy congruence involving a prime dividing $d$. The resulting avoidance event $J'$ is independent of $G$. Moreover
\[
\Pr(J'\setminus J)\le (B/\eta)\sum_{p\mid d}p^{-b_p}=o(1).
\]
Indeed for each of the at most $B/\eta$ centers, all such congruences involving a given prime imply the very same residue modulo $p^{b_p}$. Now use $\Pr(G\cap J)\le\Pr(G)\Pr(J')$ and (6). All errors in (6)--(7) are uniform for fixed $B,\eta$, even when the number of congruences is unbounded.

\subsection{A necessary concentration if most lifts can be covered}

On $E\cap\{\bar N\le B\}$, the conditional probability of being uncovered given $J$ is at most $\xi/\Pr(J)=o(1)$. On $J$ any failure uses a large order or a center of weight at most $\eta$. Summing (7) for those occurrences gives
\[
F_{\rm large}+F_\eta\ge1-o(1). \tag{8}
\]
Take $B>4/\alpha$ so this holds on a set of measure at least $\alpha/2$ by Markov. Write $G_\eta=F_{\rm large}+F_\eta$. By (2) and (5), $\|G_\eta-\mathbb E G_\eta\|_2\ll\eta^{1/4}+o(1)$. Therefore
\[
1-O_\alpha(\eta^{1/4})-o(1)\le\mathbb E G_\eta
 \le\mathbb E\bar N\le 1+o(1).
\]
Taking $n\to\infty$ first, then $\eta\downarrow0$, yields $\mathbb E\bar N\to1$ and $\|\bar N-1\|_1=o(1)$, since $\bar N-G_\eta\ge0$. For any shortened radii $z_u\le1$ the cap loss is pointwise at most the cap loss for full radii, by monotonicity of $(x-\eta)_+$. Thus for \emph{any} such sequence of shortened counts $N_z$,
\[
\|\overline{N_z}-2\sum z_u/n\|_1=o(1). \tag{9}
\]
This last conclusion uses the same sequence with the alleged low uncovered proportion. Concentration without that hypothesis has not been asserted.

\subsection{A three-point step to keep the intervals symmetric}

Pass to the coordinate $x=nt$ of \sect{3} and identify each function of $t$ with its pullback. Choose $\lambda\to0$ so slowly that $\lambda\ge n^{-1/2}$ and each of
$\xi$, $\big|2|U|/n-1\big|$, and the supremum of the errors in (9) over $z$ is $o(\lambda)$. Uniformity follows either directly from the preceding subsection or by choosing a near-maximizer of the error for each $n$. Take $D>0$ such that $\sum\min(1,Du)=\lambda n$, possible since $|U|/n\to1/2$. Put $c=\alpha^3/12$ and $z_u=1-\min(1,cDu)$, giving
\[
\mathbb E (N-N_z)\ge 2c\lambda.
\]
The difference counts exactly the old marks in \emph{both} directions, a.e. Averages on fibres satisfy $\bar N=1+o(\lambda)$ and $\bar N-\overline{N_z}\ge2c\lambda-o(\lambda)$ outside a set of measure $o(1)$, by (9) and Markov (use a vanishing tolerance times $\lambda$).

Take a uniform $\tau_0\bmod1$ and three independent uniform offsets $s_i\in[0,D]$. All three $\tau_i=\tau_0+qs_i/n$ belong to $E$ with probability at least $\alpha^3$ by Jensen. With probability at least $\alpha^3/2$ this holds with their pairwise separations in \emph{offsets} all at least $cD$, since each pair of offsets violates this with probability at most $2c$. Put the three offsets in increasing order and use the middle base point, which is uniform, excluding the exceptional set just obtained. Apply (3) of \sect{3} toward the largest offset and its reflected version toward the smallest, averaging on the middle fibre. Summing gives
\[
\bar N-\overline{N_z}
 \le 2(\bar N-1)+4\xi+\overline{C_+}+\overline{C_-},
\]
where the two transition counts use the corresponding gaps. Thus on an event of probability bounded away from zero the sum of the two averaged transition counts is at least $2c\lambda-o(\lambda)$. But the middle base is uniform conditional on the offsets. Each gap of three ordered uniforms has density at most $3/D$ on $[0,D]$. Reflection preserves uniformity. By (2) of \sect{3} the expectation of the sum is $o(\lambda)$, a contradiction. This proves (C).

\subsection{Removing the additional conditions on orders}

If the lemma fails, pass to a subsequence on which the measure of the intersection tends to zero. Write $D_0=\min_{u\in U}d_u\to\infty$; we may suppose $U$ nonempty. Discarding $o(n)$ speeds costs $o(1)$ in measure when they are restored.
Choose an integer $P\to\infty$ very slowly. Put $L=\lceil 3\log_2 P\rceil$, $K=\lceil P^3 L\rceil$, requiring $D_0>P^{(K+L)P}$, which is possible with this order of choices. For $p\le P$ put $b_p=L$, for $p>P$ put $b_p=1$. For every small prime $p\le P$ choose an integer $s_p$ uniformly in $\{0,\ldots,K-1\}$. Replace $q$ by
\[
Q=q\Big/\prod_{p\le P}p^{\min(s_p,\nu_p(q))}.
\]
For clarity, $P$ can be the largest integer $m\ge2$ for which $m^{(K(m)+L(m))m}<D_0$, with $K(m),L(m)$ given by the displayed choices at $P=m$. Each fixed $m$ eventually qualifies. For each $p\le P$, write $a=\nu_p(q)$, $b=\nu_p(u)$. Recomputing the gcd after division gives exactly
\[
 \nu_p(d_u(Q))=((a-s_p)_+-b)_+=(a-b-s_p)_+
             =(\nu_p(d_u(q))-s_p)_+ .
\]
Thus at most $L-1$ choices of $s_p$ leave this exponent strictly between $0$ and $L$. On average at most $|U|PL/K=o(n)$ speeds have any of these exponents strictly between 0 and $L$. Choose a realization achieving this bound and set these speeds aside. In particular $d_u(Q)\ge D_0/(q/Q)\ge D_0/P^{KP}>1$. Every remaining order now has the stipulated minimum positive exponents.

Choose a random subset of the primes $p>P$ dividing $Q$, independently with probabilities $P^{1/3}/p$. Write $Q=Q_0Q_1$ with $Q_1$ the product of the selected full prime powers. The expected reciprocal sum of selected primes is $O(P^{-2/3})$. Any speed with
$\sum_{p>P,\ p\mid d_u(Q)}1/p\ge P^{-1/6}$
is missed by all selected primes with probability at most $\exp(-P^{1/6})$. Hence there is a choice with reciprocal sum $o(1)$ and only $o(n)$ such missed speeds, by Markov. Set those missed exceptions aside. Partition the remainder into $U_1$ whose orders involve at least one selected prime and $U_0$ whose orders do not.

\par\noindent$\bullet$\enspace For $U_0$ with modulus $Q_0$, all orders are unchanged from $Q$, exceed 1 and have reciprocal sums at most $P^{-1/6}+P^{-2}$. The constraints defining $E_0$ are invariant under $Q_0$ shifts. By (C), the measure of the intersection for $E_0$ and the good set of $U_0$ is bounded away from zero.
\par\noindent$\bullet$\enspace For $U_1$ with modulus $Q_1$, each order exceeds 1 and has reciprocal sum $o(1)$ by construction. Every $u\in U_0$ is divisible by $Q_1$, and $E_0$ is invariant under shifts by $1/Q_1$. Thus all earlier constraints are invariant under $Q_1$ shifts. Another application of (C) gives the same bounded-away-from-zero conclusion for all remaining speeds.

For clarity, at either application of (C), if an invariant measurable set has measure at least $\beta>0$, then integration of $\bar H$ over its base cannot tend to zero, even on a subsequence. Otherwise at least $\beta/2$ of the base would have $\bar H\le\xi\to0$ by Markov. If a group is empty its step may be skipped. Restoring the discarded speeds now contradicts the assumed limit zero, proving the lemma.

\section{Short generation from three-term relations}\label{sec:67}
We use the design matrix method of Barak, Dvir, Wigderson and Yehudayoff~\cite{BDWY}. To bound the coefficients as well as the rank we first construct a short elimination order.
\begin{lemma}\label{l:design}

Take at most $n$ labeled numbers $v_i$ and a fixed list of inputs $a=(a_1,\ldots,a_d)$ with $d\le 2\log n$. No independence condition is needed. Suppose the following hold for $H\ge2$, $c>0$.

\par\noindent$\bullet$\enspace Unordered triples of distinct labels have nonnegative weights of sum at least $c$ and load at most $1/n^2$ on each pair.
\par\noindent$\bullet$\enspace For each positive-weight triple there is an equation
\[
h_i v_i+h_j v_j+h_k v_k+g\cdot a=0
\]
with integer coefficients bounded in absolute value by $H$ and $h_i h_j h_k\ne0$.

Then for large $n$ a set of at least $\delta(c)n$ labels can be expressed in terms of the inputs and at most $D(c)$ additional \emph{labels}, by rational linear expressions of height
\[
\exp\{O_c(\log^2(2n)\log(2H))\}. \tag{1}
\]
Height here bounds simultaneously the positive denominator and the absolute values of the integer numerators. One may take the additional labels from the represented set. The result also holds for vectors in place of numbers with the same equations.

\end{lemma}
\subsection{Finding few generating labels in a bounded number of rounds}

Assume $c\le 1/6$. Greedily keep triples, removing all triples containing any pair of the last one kept. At least $cn^2/3$ are kept, by the weight condition. Repeatedly delete vertices of degree less than $\theta n$, with $\theta=c/6$. At least $cn^2/6$ edges survive. In the remaining system of $l$ vertices every vertex has at least $\theta n$ pairwise disjoint repairing pairs, since each pair occurs in at most one edge. Thus $l\ge2\theta n$. The kernel on these $l$ variables \emph{with inputs set to zero} has dimension $O_c(1)$ as follows.

Set $t=\lfloor\theta n/3\rfloor$. Assign to each surviving index $t$ incident triples with no repeated assignments, by Hall's theorem, since every subset of indices meets at least its size times $(\theta n)/3$ triples. Take the $lt$ assigned triples and form a matrix $M$ with one linear dependence per triple, all three entries nonzero. Every pair of columns occurs together at most once.

Multiply columns by positive numbers $e^{x_i/2}$ and then normalize each row in Euclidean norm. The column squared norms can be brought arbitrarily close to $t$ simultaneously. In fact
\[
\Phi(x)=\sum_a\log\left(\sum_i M_{ai}^2e^{x_i}\right)-t\sum_i x_i
\]
is bounded below by retaining the assigned term in each row. Its gradient is the vector of squared column norms after normalization minus $t$. The Hessian of each logarithm is the covariance of a distribution on the unit coordinate vectors, hence has operator norm at most one. Thus at points approaching the infimum, the gradient tends to zero, by comparing with the step $-\nabla\Phi/(lt)$.

Write $G$ for the Gram matrix of the scaled columns. Off-diagonal entries have magnitude at most one by the codegrees. Therefore $\|G-tI\|_{\rm F}^2\le l^2+o(1)$ as the scaling tends to the indicated limit for fixed $n$. Each zero eigenvalue costs $t^2$. The rank is unchanged by the scaling, so $\dim\ker M\le l^2/t^2=O_c(1)$.

We generate all the remaining variables from $O_c(\log n)$ seed variables and the inputs. Each step uses one equation with \emph{one previously generated variable and one seed} as the two other vertices, or simply adds a seed. In addition to the number of seeds, the longest chain of such steps is $O_c(\log n)$.

Suppose $S$ has been generated and is not yet all $l$ vertices. Call a remaining vertex exposed if at least $\theta n/4$ of its repairing pairs meet $S$. If at least $\theta n/4$ vertices are exposed, one can generate all of them using $O_c(\log n)$ more seeds. Indeed for each exposed vertex select a partner in $S$ from each such pair, and put the opposite partners on a list. The list has at least $\theta n/4$ different vertices. Take $O_c(\log n)$ independent uniform samples from the $l$ vertices. The probability of missing any one list is at most $(1-\theta/4)^{O_c(\log n)}$, which we make less than $1/(2n)$. Add the samples as seeds and use one step per exposed vertex in parallel. A previously generated variable may now be designated as a seed.

Otherwise let $U$ consist of the remaining unexposed vertices. If $U$ is empty, use the same sampling step to finish. If not empty, each vertex of $U$ has at least $\theta n/2$ repairing pairs inside $U$, since at most $\theta n/4$ further pairs meet the exposed vertices. Start a set $T\subseteq U$ with one new seed. While $|T|<\theta n/4$, every member has at least $\theta n/4$ repairing pairs inside $U\setminus T$. Thus some $y\in U\setminus T$ belongs to at least $\theta |T|/2$ of these pairs, by summing both endpoints and dividing by at most $n$. Their opposite partners are different, since each pair containing $y$ occurs only once. Use $y$ as a seed and add these new outputs and $y$ to $T$. Each output uses a previous member of $T$ and $y$. Within $O_c(\log n)$ steps this generates at least $\theta n/4$ further vertices. Add $T$ to $S$ and repeat the alternatives. Except for a possible last step every stage gains at least $\theta n/4$ vertices, proving the bounds.

\subsection{Controlling the elimination}

Declare all vertices ever designated seeds to be free at the start, disregarding any former expression for them. For all other vertices choose their generation equations. Substituting along chains gives expressions of height at most
\[
H_1=(3H)^{O_c(\log n)} .
\]
In one step multiply the previous common denominator by the absolute value of the coefficient being solved for. Each numerator is bounded by $3H$ times the previous height, since one of the partners is a seed. This avoids powering the denominators by two at each stage.

Substitute in \emph{all} retained equations. Each new row on the seed variables and the inputs has integral coefficients after clearing its at most three denominators, bounded by $4HH_1^3$. There are $s=O_c(\log n)$ seed variables. With zero input the kernel of these substituted rows on the seeds injects into the kernel on all $l$ variables, since the seed expressions at their own vertices are the identity. Therefore the column rank on the seeds is $r\ge s-O_c(1)$. Choose an invertible $r$-row, $r$-column minor. Solve those $r$ seed variables in terms of the other $s-r$ and the inputs. This holds for every actual solution even if the remaining variables satisfy further constraints. By Cramer's rule the same denominator works for these solves, with numerator and denominator bounds $\max(1,r!(4HH_1^3)^r)$. Substitution back in the generation expressions, multiplying the two denominators and summing at most $s+1$ terms per coefficient, gives (1). Indeed, putting $D_*=\max(1,r!(4HH_1^3)^r)$, the final height is at most $(s+1)H_1 D_*$. Its logarithm is $O_c(\log^2(2n)\log(2H))$ because $r\le s=O_c(\log n)$. This proves the statement.

The bound on one denominator per label is not a bound on their least common multiple. For example multiplying each variable in a dense system by its own prime can preserve short triple relations after moderate enlargement of the row heights. The next step will avoid a simultaneous denominator bound in the comparison of probabilities.

\section{Comparison of rational tests on a long period}\label{sec:68}
We use Braverman's theorem \cite[Corollary 2]{Braverman}. For each fixed depth $d$ there exists $c_d$ such that a Boolean circuit of that depth with at most $m$ gates, unbounded fan-in AND and OR and input negations, has expectation within $\epsilon$ of its uniform expectation under any distribution whose every set of at most $(\log(2m/\epsilon))^{c_d}$ bits is jointly uniform, for sufficiently large $m$. The number of bits may be included in $m$. Only the existence of the exponent matters here.
\begin{lemma}\label{l:compare}

Write $b=(b_1,\ldots,b_D)$ for positive integers, $D\le 2\log n$, $S\ge n$ and $n$ sufficiently large. There is an absolute $C>1$ such that, if
\[
h\cdot b\ne0\qquad
       (0\ne h\in\mathbb Z^D,\quad \|h\|_\infty\le\exp((\log S)^C)), \tag{1}
\]
the following two experiments agree to additive error at most $S^{-10}$ on the tests specified below.

Take at most $S$ nonzero forms $F_j(z)=a_j\cdot z/q_j$, where $a_j\in\mathbb Z^D$, $1\le q_j\in\mathbb Z$ and $\max(q_j,\|a_j\|_\infty)\le S$. Test membership of $F_j(z)\bmod1$ in a specified circular interval, and take any Boolean circuit on the outcomes using only unbounded fan-in AND and OR and unary NOT, of depth at most 12 and at most $S$ gates. Let $L$ be any positive integer divisible by all $q_j$.

\par\noindent(i) Use $z=b t\bmod L$ with $t$ uniform on $[0,L)$.
\par\noindent(ii) Use $D$ independent uniform $z_i\bmod L$.

The upper bound on $L$ is unrestricted. When each $F_j(b)$ is integral, the first experiment gives exactly the original test with $t$ uniform on $[0,1)$. In the second experiment one can increase $L$ to any multiple without changing the joint law. Empty lists or constant Boolean tests can be treated without the hypothesis (1).

\end{lemma}
\subsection{Proof of the comparison lemma}

All nonzero forms have uniform phase in either experiment, using (1) for the first. First add to each $z_i$ independently a perturbation on $\mathbb R/L\mathbb Z$ of density $K_m(x/L)/L$ in length measure, where $m=\lceil L S^{40}\rceil$ and
\[
K_m(u)=\frac3{2m^3+m}\left|\sum_{k=0}^{m-1}e^{2\pi i k u}\right|^4 .
\]
This kernel has integral one, degree at most $2m$, and mean circle distance $O(1/m)$ in unit coordinates. Indeed the unnormalized integral is $m^2+2\sum_{j=1}^{m-1}j^2=(2m^3+m)/3$, and splitting at $1/m$ with the geometric sum bounded by $\min(m,1/(2\|u\|))$ gives the moment bound. Hence the perturbations in length coordinates have mean absolute size $O(S^{-40})$ when lifted to the shortest representatives. The probability of changing any test is $O(DS^2 S^{-40})$, by conditioning on the perturbations and using the uniform marginals. We denote the perturbed coordinates by $z_i'$.

For any $d_i\mid L$ with $d_i\le S^r$, the vector of $z_i'\bmod d_i$ is exactly product uniform in either experiment provided
\[
5 S^{40+2r}\le \exp((\log S)^C), \tag{2}
\]
\emph{if} $\operatorname{lcm}(d_1,\ldots,d_D)\le S^r$ as well. Indeed the smoothing retains only characters of frequencies $k_i/d_i$ of magnitude at most $2m/L\le 4S^{40}$. Multiplying such a frequency vector by the common lcm gives an integer vector in the box of (1). Thus in the first experiment every nonconstant product character has zero average over $t$, because its unscaled frequency on $t$ is a nonzero multiple of $1/L$. More explicitly, let $D'=\operatorname{lcm}_i d_i$ and $h_i=k_iD'/d_i$. If some $k_i\ne0$ then $h\ne0$, $|h|\le4S^{40+r}$, and $a=h\cdot b\ne0$ by (1). Since $D'\mid L$, the time average is
\[
  \frac1L\int_0^L \exp(2\pi i a t/D')\,dt
   =\frac{D'}{2\pi i a L}\big(\exp(2\pi i a L/D')-1\big)=0 .
\]
This argument uses a continuous time integral; no coprimality with $L$ is required. It also covers $d_i=1$.

For each prime appearing in a denominator take its highest power $P$ occurring there. Each such $P$ is at most $S$, and the number of these powers is at most $S\log_2 S$. Put $B=\lceil 50\log_2 S\rceil$. Encode the fractional part of each $z_i'$ by the first $B$ binary digits. Also encode each residue $M_{i,P}=\lfloor z_i'\rfloor\bmod P$ by the first $B$ binary digits of
\[
(M_{i,P}+U_{i,P})/P
\]
with fresh independent uniforms $U_{i,P}$ on $[0,1)$. These are separate blocks of bits. The uniform marginal property and the Chinese remainder theorem give exact joint uniformity of \emph{any} set of at most $r$ bits under (2): use for each $d_i$ the product of the prime powers touched at that coordinate. Fractional parts are independent of these residues; the common lcm also uses at most $r$ factors. In experiment (ii) the entire bit string is uniform.

Decode each residue by multiplying the dyadic truncation by $P$ and taking the floor. Under either law its failure probability is at most $P2^{-B}$ per block. All blocks decode correctly except with probability $O(DS^2\log(2S)2^{-B})$. For a single test it is enough to use the prime powers for primes dividing its \emph{own} denominator. Their residues determine $\lfloor z_i'\rfloor\bmod q_j$ by reduction and the Chinese remainder theorem. With correct residues, the fractional approximations cause a phase error of at most $DS2^{-B}$ per form. A union bound for the uniform marginals gives probability $O(DS^2 2^{-B})$ of a changed answer due to that error. All estimates are for entire Boolean outputs, including intersections with complements.

A single decoded test uses at most $D B(1+\log_2 S)$ bits. Its truth table gives a depth-two circuit of size $\exp(O((\log S)^3))$, even for arbitrary fixed real interval endpoints. Use both polarities and push negations to the inputs by De Morgan's laws. The composed circuit has bounded depth and size $\le \exp((\log S)^4)$ for large $n$. By Braverman with error $S^{-15}$ it suffices to take $r$ bounded by a fixed power of $\log S$. Choose $C$ large enough to ensure (2) for this choice. All remaining errors combined are smaller than $S^{-10}-S^{-15}$ for large $n$, proving the lemma.

\subsection{Scope}

It would not suffice to use independence of the original fractional phases and ignore the integral parts. A rational division can read those integral parts. The lemma avoids a dependence on the full lcm by reading few primes per test and then using limited independence to control a Boolean combination of many tests. It does not apply to arbitrary high-depth functions of the tests or supply a lower bound for events below its additive resolution.

\section{Conditional escape outside short rational spans}\label{sec:69}
The next lemma bounds the probability of avoiding many intervals after conditioning on an event determined by a short list. We only require the absence of short relations at specified heights.

Call a list $H$-free if it has no nontrivial vanishing integer linear combination of coefficient magnitudes at most $H$. For a list $a$ let $[a]_H$ denote all numbers
\[
z\cdot a/q,\qquad |z_j|\le H,\quad 1\le q\le H,
                 \qquad z_j,q\in\mathbb Z .
\]
A number in this set has at least one such representation. There is no common denominator required between different numbers.

\begin{lemma}\label{l:escape} For every $A>0$ and $\epsilon>0$ there are constants $D,C,n_0$ and $\rho>0$ with the following property. Take $n\ge n_0$ and any $S\ge n^2$, set $H=\exp((\log S)^C)$, and let $b$ be a list of at most $\log n$ positive integers, possibly empty. Let $G$ be the event that all of at most $n$ positive integer speeds in $[b]_S$ avoid specified circular intervals at time $t$ uniform modulo 1. Suppose $\Pr(G)\ge 1/S$.

Let $v_i$ be at most $n$ further positive integer labels, with events $A_i=\{v_i t\bmod1\in E_i\}$ for circular intervals of lengths $p_i\le A/n$. Assume

\par\noindent$\bullet$\enspace $b$ and every $(b,v_i)$ are $H$-free.
\par\noindent$\bullet$\enspace For every list $J$ of at most $D$ of the further indices, at most $\rho n$ further labels lie in $[b,v_J]_H$, where the notation concatenates the two lists.

Then
\[
\Pr(\text{none of the }A_i\mid G)\ \ge\
                    \exp(-\textstyle\sum_i p_i)-\epsilon . \tag{1}
\]
\end{lemma}
The intervals may be shifted independently. This is a lower bound. Multiple nearly equivalent labels can make the left side much larger than the exponential.

\subsection{Choosing three heights by the mass of independent sets}

Fix $A,\epsilon$ and take a sufficiently large odd truncation order $h$ such that the Taylor polynomial for $\exp(-x)$ of that order has error $<\epsilon/2$ on $[0,A]$. Suppose the claim is false. Take a sequence of failures with $n\to\infty$, $D,C\to\infty$ and $\rho\to0$. Denote conditional probability given $G$ by $\mathbb P$, and the corresponding expectation by $\mathbb E$ throughout the proof.

Call $I$ independent at $T$ when $(b,v_I)$ is $T$-free. At heights $T\ge\exp((\log S)^{C_0})$, with $C_0$ a sufficiently large absolute constant, for $s=|I|\le h+1$ and $I$ independent at $T$,
\[
\mathbb P(A_i,\ i\in I)=\prod_{i\in I}p_i+o(n^{-h-2}). \tag{2}
\]
Indeed use \sect{68} with size parameter $S^{100+h}$ and the basis list $(b,v_I)$. The comparison makes the new coordinates independent of the entire base, and applies also to $G$ itself. If the comparison error for each joint event is $\Delta$, the error in a conditional probability is at most $2S\Delta$, by subtracting the two ratios. Division by $\Pr(G)\ge1/S$ gives the stated uniform error for sufficiently large $n$. We use the word basis for a list passing the indicated height test only. The dimension bound $2\log n$ is valid since $h$ is fixed.

For $1\le s\le h+1$ consider
\[
m_s(T)=\sum_{\substack{|I|=s\\ I\ {\rm independent\ at}\ T}}
                                \mathbb P(A_i,\ i\in I).
\]
These are nonincreasing in $T$ and bounded above by $A^s/s!+o(1)$ in the range of (2). Use successive heights $T_j=\exp((\log S)^{C_0^j})$ starting at $j=1$, up to the largest $j$ with $C_0^j\le C$. The number of levels tends to infinity. We may select three consecutive levels $R_0,R_1,R_2$, with at least one more level available after them, such that
\[
m_s(R_0)-m_s(R_2)=o(1)\qquad (1\le s\le h+1). \tag{3}
\]
Use disjoint triples of levels and the sum of the finitely many monotone differences. Choose $C_0$ strictly larger than the exponent in \sect{68} plus 2. Thus a list independent at $R_{j+1}$ permits every test below of height $R_j^{100+h}$ under \sect{68}, with error after conditioning $o(n^{-h-2})$. Also the height bound in \sect{67} applied at $R_1$ is below $R_2$ for large $n$. All these statements hold uniformly even for the selected levels depending on $n$.

\subsection{Selecting active labels}

For an index set $I$ put
\[
\mathcal C_T(I)=\{k\notin I:v_k\in[b,v_I]_T\}.
\]
Call label $i$ active if
\[
F_i=A_i\ \cap\
                    \bigcap_{\substack{j<i\\j\in\mathcal C_{R_0}(\{i\})}}
                               A_j^{\,c}
\]
occurs. Use the same fixed order on all labels. The void events agree exactly, since the first hit always qualifies. Two different active labels are independent together at $R_0$: any relation would have both coefficients nonzero by singleton freeness, and would exclude the later label.

For each $i$ choose expressions for the earlier tests in $F_i$ using $b,v_i$ of height at most $R_0$. At independent uniform coordinates for $b$ with values denoted by $\beta$, let $f_i(\beta)$ be the probability of this Boolean expression with an additional independent uniform coordinate for $v_i$, in the model of \sect{68}. Throughout we may use one common period $L$ for all calculations in the comparison experiment by taking any multiple of all the finitely many denominators used, including those created by substitutions. The event $G^*$ is the corresponding expression for $G$ on the base. Each $0\le f_i\le p_i$ because $A_i$ uses just that additional coordinate. Write $\Lambda=\sum_i f_i\le\sum_i p_i$.

If $|I|\le h$ is independent at $R_1$, \sect{68} gives
\[
\mathbb P(F_i,\ i\in I)=
        \mathbb E^*\!\left[\prod_{i\in I} f_i(\beta)\ \bigg|\ G^*\right]
                                      +o(n^{-h-2}). \tag{4}
\]
It is crucial that the Boolean expression for each selected label can use many earlier labels but only the \emph{one} additional coordinate assigned to it. Even if two expressions somewhere describe the same integer speed, using their indicated formulas gives the correct scalar test, to which the comparison applies. In the model the tests in distinct groups are functions of disjoint extra coordinates once the base is fixed.

In expanding $\Lambda^s$ the total weight of ordered lists that repeat an index or lose independence at $R_1$ is $o(1)$ uniformly in $\beta$, for fixed $s\le h$. At the first failing index either it repeats or it lies in $[b,v_J]_{R_1}$ for the preceding set $J$, since the preceding list was free. The concentration assumption gives total weight at most $\rho A+sA/n$ at that step. Thus by (4) the expected number of active independent $s$-sets at $R_1$ equals
\[
\mathbb E^*[\Lambda^s/s!\mid G^*]+o(1). \tag{5}
\]

\subsection{Witnesses for a dependent extension}

For $1\le s\le h$ let $b_s$ be the sum, over $s$-sets $I$ independent at $R_1$, of the conditional probability that all of $I$ are active and some label in $\mathcal C_{R_1}(I)$ is active too. We prove $b_s=o(1)$ by induction. For $s=1$ the extra label gives a pair independent at $R_0$ but not $R_1$, and (3) with $s=2$ bounds the sum, counting each pair at most twice. For size zero there is no witness.

For larger $s$ we may restrict $I$ to be independent at $R_2$, by (3) and $F_i\subseteq A_i$. Discard contributions with a witness for a proper subset $J\subset I$. To justify this, let $B_J$ be the event that $J$ is active with an active witness in $\mathcal C_{R_1}(J)$. For $I$ independent at $R_2$,
\[
\mathbb P(B_J,\ F_i\text{ for }i\in I\setminus J)
       \le \mathbb P(B_J)\prod_{i\in I\setminus J}p_i +o(n^{-h-2}). \tag{6}
\]
Indeed dominate $F_i$ in the extension by $A_i$. Write every candidate witness $k$ as an expression of height at most $R_1$ in $b,v_J$. Then substitute for $k$ in its selection rule, whose other tests have height at most $R_0$ in $b,v_k$. Every resulting form has height at most $2R_1^2$: one rational linear combination is substituted for \emph{one} variable at each such occurrence. All describe positive integer speeds on the original line. This gives a bounded-depth Boolean test for $B_J$ on $b,v_J$ only, of at most $O_h(n^2)$ gates and tests, depth at most 12 even after taking the conjunction with $G$ and the extra raw hits. Apply \sect{68} to the full list and to the test without extra hits, using exactly the same expressions. The added coordinates are independent in the comparison experiment and their hit probabilities are $p_i$. For example, at comparison scale $Q_*=R_1^{100+h}$ the same two comparisons, with and without the extra hits, cost at most $4S Q_*^{-10}$ in total after conditioning on $G$. This is uniform in $J,I$ and all witness lists. The factors $p_i$ are at most one. This proves (6) without dividing by the probability of $B_J$. Summing the errors over at most $2^s n^s$ choices and using $\sum p_i\le A$, the discarded contribution is $o(1)$ by the induction hypothesis.

\subsection{Producing a design without a matroid at finite height}

We show the remaining contribution is $o(1)$. Suppose it stays above $\kappa>0$ on a subsequence. Remove the last two labels of each $I$ to leave a set of anchors $B$, of size $s-2$. For some $B$ the expected number $N$ of contributing pairs $i,j$ at that anchor is at least $\kappa n^{-(s-2)}$. The count already requires all anchors active. Here a contributing pair means that $I=B\cup\{i,j\}$ is active, independent at $R_2$, has an active witness in $\mathcal C_{R_1}(I)$ and has no such witness at $R_1$ for any proper subset.

Fix this $B$. At an outcome take the set $P$ of endpoints of contributing pairs and put $l=|P|$. Whenever $i\in P$ and $k$ is \emph{any} other active label outside $B$, the pair $i,k$ together with $B$ is independent at $R_1$. Otherwise $B\cup\{i\}$ has an active witness, since it is itself independent. Thus every triple in $P$ dependent at $R_1$ with $B$ has a relation with all three coefficients nonzero. No geometric closure property is needed. Let $U$ count triples in $P$ independent with $B$ at $R_1$. From (2), summing over all triples,
\[
\mathbb E U\le C_{A,h} n^{-(s-2)} . \tag{7}
\]
The events in this count involve $s+1$ raw hits, including the anchors.

Choose an integer $T>3$. At $l\ge T$ give each of the dependent triples of $P$ weight $1/(l-2)$. Each pair carries at most one. The sum of weights is
\[
\frac{l(l-1)}6-\frac{U}{l-2}
                  \ \ge\ \frac N3-\frac U{T-2}.
\]
At $l<T$ and $N>0$, choose one contributing pair and one of its active witnesses, and give this triple weight one. Its three coefficients are nonzero, since no proper subset has a witness, and each of its pairs is independent together with $B$ at $R_1$, by the observation about endpoints. This weight is at least $N/T^2$. When $N=0$ assign nothing.

If the outcomes with $l\ge T$ contribute at least half the expectation of $N$, choose $T$ fixed sufficiently large in terms of $\kappa,A,h$ to make the expected weight at least $(\kappa/12)n^{-(s-2)}$ by (7). Otherwise the small outcomes give at least $(\kappa/(2T^2))n^{-(s-2)}$. More precisely choose $T$ first using (7) and then apply this dichotomy. For each pair used, its expected load is at most $C'_{A,h} n^{-s}$ by (2), since the pair and $B$ are independent at $R_1$ and all active. Multiply the expected weights by $n^{s-2}/C'_{A,h}$. This satisfies \sect{67} at height $R_1$ with fixed positive total weight, inputs $(b,v_B)$, and pair loads at most $1/n^2$.

It follows that a positive proportion of the labels lie in $[b,v_B,v_J]_{R_2}$ for some bounded number of additional labels $J$. This contradicts $D\to\infty,\rho\to0$. We have proved $b_s=o(1)$. The step using independent triples in (7) prevents a loss from treating a plane with many active points as a list of separate triple events.

\subsection{Pointwise truncation}

On the active set, call a subset dependent if it is not independent at $R_1$. For every inclusion-minimal dependent subset forbid its subset obtained by deleting the least member. Count $a_s$ subsets of size $s$ containing no forbidden subset, with $a_0=1$. All counted sets are independent. Every independent set lost from this count has an extra active witness in its $R_1$ closure: use the omitted member of a minimal dependence, whose coefficient is nonzero. Hence (5) also holds for $\mathbb E a_s$, by the estimates for $b_s$.

At a nonempty outcome the least active member lies in no forbidden subset. Toggling that member pairs the counted sets of opposite parity with any unpaired sets at the truncation order only. Therefore at our odd $h$ the alternating sum up to $h$ is a lower bound for the indicator of no active label. This uses only the downward closure of independence, and does not assume the exchange axiom. Taking expectations and using $0\le\Lambda\le\sum p_i\le A$, the Taylor choice gives (1), contradicting our sequence of failures. This completes the proof.

\section{A bounded number of rational generators}\label{sec:70}
\begin{lemma}\label{l:rational}

For each fixed $A>0$ and $B_*>1$ there are constants $d,c_0,c_1,C>0$ with the following property. Take any list of at most $n$ positive integers, each with a forbidden circular interval for its phase of length $p_i\le A/n$. Write $g(I)$ for the probability that no label in $I$ hits its forbidden interval at a uniform time modulo 1. Use $V$ for the full set of labels. For every integer $u\ge1$ and all sufficiently large $n$ (threshold independent of $u$) there exists a sublist $W$ containing at most $d$ generators $b$ such that
\[
\begin{split}
      W&\subseteq [b]_S,\qquad
           n^2\le S\le\exp((\log n)^{C^{u+1}}),\\
      g(W)&\le c_0 g(V)+n^{-2}+\exp(-c_1 u).                       
 \end{split} \tag{1}
\]
The containment concerns the values of the labels, and $b$ is a list of at most $d$ labels chosen from $W$. We can take $b$ to be $\exp((\log S)^{B_*})$-free, with the convention that the empty list is free. A version with a prescribed error $0<\xi<1$ keeps $d$ bounded independently of $\xi$ and gives a height $\exp((\log n)^{O_{A,B_*}(\xi^{-O_{A,B_*}(1)})})$ and final additive error at most $\xi$ by taking $u=O_{A,B_*}(1+\log(1/\xi))$ and $n$ sufficiently large. These are existence constants.

\end{lemma}
In particular if $g(V)\to0$, there are sublists $W$ with $g(W)\to0$ generated in this sense by at most $d$ labels with logarithmic height $n^{o(1)}$. Use $u\to\infty$ so slowly that $C^{u+1}\log\log n=o(\log n)$. More quantitatively one can take $u$ a small fixed positive multiple of $\log\log n$, rounded down, obtaining a fixed negative power of $\log n$ as the additive error and still logarithmic height $n^{o(1)}$.

\subsection{Proof of the rational representation}

Apply \sect{69} with $\epsilon=e^{-A}/4$, giving fixed $D,C_*,\rho$, and enlarge $C_*$ to at least $\max(3,B_*)$. Put $\delta=e^{-A}/4$. Start with no generators, $S=n^2$, and keep the current list $W=V\cap[b]_S$. Always write $H=\exp((\log S)^{C_*})$ at the current step. Perform the following tests in order.

\par\noindent(1) If $b$ is not $H$-free, use a short relation to discard one generator, expressing it in the others with height at most $H$. Increase $S$ to $2SH$. All previous elements of $W$ remain: one substitution of height $H$ in an expression of height $S$ has height at most $2SH$. Restart.
\par\noindent(2) If $g(W)\le n^{-2}$, stop. Also stop if $u$ decreases of type 4 below have already occurred.
\par\noindent(3) Set $W'=V\cap[b]_H$ and $R=V\setminus W'$. If a list $J$ of at most $D$ labels in $R$ has more than $\rho n$ labels of $R$ in $[b,v_J]_H$, adjoin $v_J$ to the generators, set $S=H$, and restart. This gains more than $\rho n$ new labels in $W$.
\par\noindent(4) If $g(W')<(1-\delta)g(W)$, set $S=H$ and restart, counting one decrease. All other steps can only decrease $g(W)$ as well.
\par\noindent(5) Otherwise apply \sect{69} with base $b$, event $G$ of no hits in $W$, and remaining list $R$. The probability of $G$ exceeds $n^{-2}\ge1/S$. Every singleton is free with the base up to $H$, by step 1 and the definition of $W'$. Thus the event of no hits on $W\cup R$ has probability at least $(3e^{-A}/4)g(W)$. Among it, hits on $W'\setminus W$ cost at most $g(W)-g(W')\le\delta g(W)$. We obtain $g(V)\ge (e^{-A}/2)g(W)$. Stop.

There are at most $\lceil 1/\rho\rceil$ additions of type 3, so at most $d=D\lceil 1/\rho\rceil$ generators, meeting the $\log n$ limit for large $n$. There are at most $d$ discards. Thus including at most $u$ decreases we have the indicated height bound since $\log(2SH)\le(\log S)^{C_*+1}$ at each restart and there are at most $u+d+\lceil 1/\rho\rceil$ restarts. This permits taking $C$ sufficiently large depending only on $A,B_*$ and the constants in \sect{69}. Step 1 precedes every stop, so the asserted freeness holds. At the second stop due to the count of decreases, $g(W)\le(1-\delta)^u$. This proves (1) with $c_0=2e^A$, $c_1=-\log(1-\delta)$.

\section{Clearing denominators in a near cover}\label{sec:71}
\begin{lemma}\label{l:box}

Write
\[
g(U)=\Pr_t\big\{\|v t\|>1/n\text{ for all }v\in U\big\}.
\]
Let $n\to\infty$ and $V$ consist of at most $n$ distinct positive integers with $g(V)\to0$. Then there exist $d=O(1)$, positive integers $b_1,\ldots,b_d\in V$, $Q\in\mathbb Z_{>0}$, $M\ge n$ and $U\subseteq V$ with
\[
\begin{gathered}
 g(U)\to0,\qquad \log M=n^{o(1)},\qquad Q\le M,\\
 v=\sum_{\ell=1}^d z_{v,\ell}\frac{b_\ell}{Q}\quad(v\in U),
   \qquad z_v\in\mathbb Z^d,\qquad \|z_v\|_\infty\le M.          
 \end{gathered} \tag{1}
\]
One may make $b$ free up to $M^B$ for any prescribed fixed $B$, or even $\exp((\log M)^B)$ for any prescribed fixed $B$. All listed expressions represent actual integers. The step lengths may be rational; equivalently the integral dilation $QU$ is contained in an ordinary integral generalized arithmetic progression through zero.

\end{lemma}
\subsection{First pass to independent base coordinates}

Use \sect{70} to get $W$ with $g(W)\to0$ represented by $b$ of bounded length at height $S\ge n^2$, $\log S=n^{o(1)}$. Choose its final freeness exponent as large as needed for \sect{68} and the extra assertion about $M$ in (1). For each $v\in W$ fix one expression
\[
v=a_v\cdot b/q_v,\qquad
        \gcd(q_v,a_{v,1},\ldots,a_{v,d})=1,\qquad
               1\le q_v\le S,\quad\|a_v\|_\infty\le S .
\]
We can use the trivial expressions for the generators. Set $L=\operatorname{lcm}_{v\in W} q_v$, $u_v=(L/q_v)a_v\in\mathbb Z^d$. The $u_v$ are nonzero and pairwise distinct up to sign by evaluation at $b$. Write $g^*(J)$ for the probability of all distances strictly above $1/n$ for $u_v\cdot X$, $v\in J$, with $X$ uniform modulo one in $d$ coordinates. By \sect{68}, using $z=L X$,
\[
|g^*(J)-g(J)|\le S^{-10}\quad(J\subseteq W). \tag{2}
\]
The operation of multiplying the forms by $L$ here is exact in the model. It is unnecessary to bound this $L$.

\subsection{Capping the prime powers}

Let $P=\lceil\log n\rceil$. For every prime $p\mid L$ put $e_p=\nu_p(L)$. If $p\le P$ take $s_p=e_p$. For $p>P$ set $s_p$ equal to the largest $s\ge1$ such that more than $n/2$ labels have $\nu_p(q_v)\ge s$, or zero if no such $s$. Then
\[
Q=\prod_{p\mid L}p^{s_p},\qquad
          \log Q\le (P+2)\log S .
\]
Indeed each small prime contributes at most $\log S$. For larger primes charge $(n/2)s_p\log p$ to the sum of the logs of the denominators, whose total is at most $n\log S$. Define
\[
U=\{v\in W:q_v\mid Q\}.
\]
Each of its expressions has integer numerator vector $z_v=(Q/q_v)a_v$ at denominator $Q$. We can use $M=S^{P+3}$, so the final freeness requirement of the lemma follows from choosing the exponent at $S$ sufficiently large, since $\log M\le O((\log S)^2)$.

\subsection{Why the remaining prime powers cannot account for the near-cover}

We prove $g^*(U)\to0$. Suppose instead that $g^*(U)$ stays above a fixed $\beta>0$ on a subsequence. For every prime with $e_p>s_p$ take the prime power $r_p=p^{e_p-s_p}$, necessarily with $p>P$. Every label of $U$ has $r_p$ dividing every entry of $u_v$. A label outside $U$ has some $p$ with $\nu_p(q_v)>s_p$. For each such label fix one such prime. At its assigned prime $a_v\bmod p$ is nonzero by the gcd condition. Choose a residue vector $h$ independently uniformly modulo each of the primes in use and combine by the Chinese remainder theorem. For each assigned label the probability of $a_v\cdot h=0\bmod p$ is $1/p$. Fix a residue vector losing at most $n/P$ such labels, and set those labels aside. Every retained label outside $U$ now satisfies $r_p\nmid u_v\cdot h$ at least at its assigned prime, for every lift of these vector residues.

For each fixed $n$ approximate $g^*$ by a generic integral scalar direction $h$ with precisely these residues. In detail add to any lift the product of these primes times $(T,T^2,\ldots,T^d)$ with $T$ tending through positive integers. The absolute values $|u_v\cdot h|$ are positive and distinct for large $T$, by nonvanishing polynomials, and the laws of $th\bmod1$ converge to Haar by the integer character test. The strip boundaries are null. Thus take $T$ sufficiently large for both the $U$ and the retained-list good probabilities to agree with their model values within $1/n$. The former stays above $\beta/2$, and the latter tends to zero by (2) and the union bound $2/P$ for the omitted labels.

This contradicts Lemma~\ref{l:fibre}. For clarity, order the $r_p$ arbitrarily and assign each retained speed outside $U$ to the \emph{last} factor failing to divide the scalar speed. At any given factor nondivisibility requires $\nu_p(q_v)>s_p$, so each such class has size at most $n/2$. Group consecutive classes greedily up to $n/2$, with adjacent groups having combined size greater than $n/2$, hence at most three nonempty groups. For each group all preceding speeds including $U$ are divisible by the product of its factors, and each new speed has order at least $P$ modulo the product. By Lemma~\ref{l:fibre}, any previous invariant good set of measure bounded below still has measure bounded below after adding this group. This holds through the bounded number of groups. There is no size restriction on $U$ in this use of \sect{5}. When no factors occur the contradiction is immediate. Thus $g^*(U)\to0$, and (2) proves the claim.

This proof does not require a scalar direction preserving nondivisibility for all vector labels simultaneously, which can be impossible. Losing $o(n)$ suffices only because the argument concerns vanishing measure.

\begin{proof}[Proof of Proposition~\ref{p:core}]
Apply Lemma~\ref{l:box} and take $c=b/Q$, $T_0=M$. Since $g_n(U)\to0$, Lemma~\ref{l:half} implies $|U|>(1/2+\xi)n$ eventually. The bound $\log M=n^{o(1)}$ is more than sufficient.
\end{proof}

\section{Controlling the residual orders}\label{sec:75}
We now turn to Proposition~\ref{p:lift}. Write $|u|$ for maximum norm on vectors and $\|x\|$ for distance to the nearest integer on scalars. All logarithms without subscripts are natural.
\subsection{A potential on orders}

Take at most $n$ positive integers $q_i$ of unrestricted size, allowing repetitions. Given $\alpha>0$, set $\beta=\epsilon=1/8$. There is an integer $Q\ge1$ with
\[
\log Q\le \frac{n}{\alpha(1-2^{-\beta})}
\]
such that the residual orders $D_i=q_i/\gcd(Q,q_i)$ satisfy
\[
\sum_{i:p\mid D_i}(D_i/p)^{-\beta}\le \alpha\log p
                       \qquad\text{for every prime }p. \tag{1}
\]
Indeed start at $Q=1$. For a violation multiply $Q$ by $p$. The potential $\sum_i D_i^{-\beta}$ increases by more than $\alpha(1-2^{-\beta})\log p$. Its final value is at most $n$, so the iteration stops and the bound follows.

There are at most $\alpha\log p$ indices of order exactly $p$. Moreover, for an absolute finite $C_*$,
\[
\sum_{i:D_i\ {\rm composite}}D_i^{-1+\epsilon}
         \le C_* \alpha,\qquad
      C_*=\sum_{j\ge2}(\log j)j^{-13/8}. \tag{2}
\]
Assign each composite to its smallest prime divisor $p$. For $D_i=p m$ with $m\ge p$ the summand is at most $p^{-2+2\epsilon+\beta}m^{-\beta}$. Now use (1).

\subsection{Conditioning against a small number of hyperplanes}

Fix any $d\ge1$. For primes in a finite set $\mathcal P$, forbid at most $m_p\le\kappa\log p$ proper affine hyperplanes in $\mathbb F_p^d$, where $\kappa>0$ is sufficiently small. Take $j$ uniform in $(\mathbb Z/N\mathbb Z)^d$ conditioned on avoiding them all, for $N$ divisible by each of these primes. The conditioning probability is at least $\prod_{p\in\mathcal P}(1-m_p/p)>0$. For $D\mid N$ and $a\in\mathbb Z^d$ with $\gcd(D,a_1,\ldots,a_d)=1$, any circle interval $I$ of length $<1$ and any shift $b$ satisfy
\[
\left|\Pr\{b+a\cdot j/D\in I\bmod1\}-|I|\right|
     \le D^{-1}\prod_{p\in\mathcal P:p\mid D}
               \frac{2^{m_p}}{1-m_p/p}
     \le D^{-1+\epsilon}. \tag{3}
\]
For example $\kappa\le\epsilon/3$ works. For a prime $D$ outside $\mathcal P$, the sharper error $1/D$ holds.

To prove this, first integrate out primes not dividing $D$ by the Chinese remainder theorem. Expand the avoidance indicators at the remaining primes by inclusion-exclusion. Each term with nonempty intersection imposes, at a prime $p$ with at least one chosen hyperplane, the condition that $j\bmod p$ belongs to one affine subspace of codimension at least one. Its probability is at most $1/p$. The coordinate $a\cdot j$ modulo the full power $p^e\parallel D$ under this condition is uniform either on all residues or on a single coset modulo $p$. This follows from uniformity of a linear form on an affine space over the field and the free lifts to $p^e$ using a coefficient prime to $p$. With no chosen hyperplane it is uniform on all residues. Thus modulo $D$ it is uniform on a coset of index dividing the product of the primes with a chosen hyperplane. The interval count on an equally spaced grid differs from length by at most the reciprocal grid size, for either endpoint convention. After multiplying by the probability of the intersection, the discrepancy of \emph{each term} is at most $1/D$. Empty intersections contribute zero. Sum and divide by the avoidance probability for these primes. For the last inequality in (3), $\log(2^{m_p}/(1-m_p/p))\le m_p(\log 2+2/p)\le\epsilon\log p$.

The hyperplanes may depend on parameters fixed before choosing $j$. No hypothesis on joint independence among the linear forms at a given prime has been used.

\section{Lifting from a majority of integral forms}\label{sec:76}
Starting from a successful point for a sublist, we shall perturb it in two ways. A discrete shift handles denominators, while a small continuous perturbation controls forms with large coefficients. The remaining margin allows smoothing in the next section.
\subsection{Setup and choice of orders}

Let $n$ be sufficiently large depending on $0<\xi<1/4$. Among $k=n-1$ labels let $J$ be represented by nonzero vectors $u_i\in\mathbb Q^d$, $1\le d\le n$. At least $(1/2+\xi)n$ of the labels have \emph{integral} vectors with $|u_i|\le T_0$, $T_0\ge1$. No bound is imposed on the remaining forms. For each nonempty proper subset $W\subsetneq [k]$ contained in $J$, assume there is $x_0\in\mathbb R^d$ such that
\[
\|u_i\cdot x_0\|\ge 1/(|W|+1)\quad(i\in W). \tag{1}
\]
Put $R=1/n+1/(4n^2)$, $R'=1/n+1/(8n^2)$ and $\delta=\xi/20$.

Use \sect{75} with $q_i$ the least positive denominator of $u_i$ for $i\in J$. Then $D_i$ is the least denominator of $Q u_i$. Choose a constant $P>1/\delta$ and $\alpha>0$ so small that
\[
C_* \alpha<\delta,\qquad
 \kappa=(2P+3)\alpha\le \epsilon/3,\qquad
                 (1-\kappa\log p/p)^{-1}\le 1+\delta
                               \quad(p\ge2). \tag{2}
\]
Let $A$ be the product of all primes $p\le Pn$ and $L_0=QA$. Thus $\log L_0=O_\xi(n)$ by \sect{75} and the elementary Chebyshev bound $\sum_{p\le x}\log p=O(x)$ (bound the primes in $(m,2m]$ by $\binom{2m}m\le4^m$ in product and use dyadic intervals).

\subsection{A real cutoff}

Put $I=\{i\in J:D_i=1\ \text{or}\ D_i\text{ prime}\le Pn\}$. We can find $T_0\le T\le T_0 e^{O_\xi(n)}$ such that, writing
\[
W=\{i\in J:D_i=1,\ |u_i|\le T\},\qquad r=k-|W|,
\]
one has
\[
\sum_{i\in I: |u_i|>T} T/|u_i|\le c r/n, \tag{3}
\]
if $c>0$ is any sufficiently small constant depending on $\xi$ and $d$ is bounded in terms of $\xi$. More generally for $1\le d\le n$ we take $c=\delta/(20d)$ and allow
$T\le T_0\exp(O_\xi(n\log(2d)))$. The first version is used below for bounded dimension.

Indeed take $T=T_0\,2^j$ for $j=0,1,\ldots$ and index $I$ by decreasing $|u_i|$, breaking ties arbitrarily. Every index $a$ in the sum is at most $r$. At a failed test the sum over these indices of $\min(1,nT/(ca|u_i|))$ reaches one. A given label contributes at most $3+\log_2(n/(ca))$ over all tests by the geometric series before it is capped and the number of possible capped terms. Sum over $a$ and use $\sum_{a=1}^n\log(n/a)\le n$. In the rest of this proof take $c=\delta/(20d)$.

\subsection{The two outcomes}

If $r=0$, all $k$ forms belong to $J$ with $Q u_i\in\mathbb Z^d$ and $|Q u_i|\le QT$. Suppose instead $r>0$. Take $x_0$ given by (1) for $W$. Draw $y$ uniformly on the cube $[-\lambda,\lambda]^d$ where
\[
\lambda=\frac{r}{8d n^2 T},\qquad
            \lambda'=\frac1{16 d n^2 T}.
\]
Given $y$, choose $j$ uniformly modulo $N$ in $d$ coordinates, with $N$ any multiple of $A$ and every $D_i$, conditioned to avoid
\[
\|u_i\cdot(x_0+y+Qj)\|\le R
        \qquad(i\in I,\ D_i>1,\ |u_i|\le T). \tag{4}
\]
Each form here has order $p$ prime and excludes at most $2Rp+1\le2P+3$ affine hyperplanes modulo $p$. By \sect{75} and (2) the number at $p$ is at most $\kappa\log p$. Hence this is a well-defined measurable law, normalized \emph{for every $y$}. In particular the marginal law of $y$ is unchanged.

Let $\theta$ be any independent random vector with $\Pr\{|\theta|>\lambda'\}\le n^{-5}$, and set $X=x_0+y+Qj+\theta$. Then
\[
\boxed{\quad
    \sum_{i\in J}\Pr\{\|u_i\cdot X\|\le R'\}
                  +2R'|[k]\setminus J| \ \le\ 1-\xi .
       \quad} \tag{5}
\]
Here and below the target requires only sufficiently large $n$. The constants controlling $L_0$ and $T/T_0$ are independent of the size of the other $u_i$ and their denominators.

\subsection{Proof of the escape estimate}

\par\noindent$\bullet$\enspace For $W$ the distance before adding $\theta$ is at least $1/(n-r)-r/(8n^2)\ge 1/n+7r/(8n^2)$. The labels tested in (4) also have distance above $R$. Both classes therefore contribute at most $n^{-4}$ together since $dT\lambda'=1/(16n^2)$.
\par\noindent$\bullet$\enspace For $i\in I$ with $|u_i|>T$, dropping the conditioning on $j$ costs a factor at most $1+\delta$ in its probability. In fact order one is unaffected. At prime order only the constraints at that prime matter \emph{at fixed $y,\theta$}, so (2) applies. After dropping those constraints, integrate $y$ in a coordinate attaining the maximum of $|u_i|$ at fixed $j,\theta$. The phase runs uniformly through an interval of length $2\lambda |u_i|$. Its hit probability is at most
\[
2R'+\frac{2R'}{2\lambda |u_i|}
                \le 2R'+\frac{10 d n T}{r |u_i|}.
\]
  Indeed the leftover fraction of a period contributes at most one period's hit length. The sum of the error terms before the factor $1+\delta$ is at most $\delta/2$ by (3).
\par\noindent$\bullet$\enspace At each composite order, apply \sect{75} (3) at fixed $y,\theta$ with $a=D_i Q u_i$ and interval of length $2R'$. The total excess over $2R'$ per label, summed over this class, is at most $C_*\alpha<\delta$. For primes $>Pn$ this excess is at most $n/(Pn)<\delta$ in total.

There are at most $r\le(1/2-\xi)n$ labels including the unrepresented ones outside $W$. Consequently the left side of (5) is at most $(1+\delta)2R'r+3\delta+n^{-4}\le 1-\xi$. No independence of the hit events is needed. The choice of $N$ does not influence these bounds. Only the modulus $A$ is used for conditioning, which will allow a trigonometric test of short period even when the common multiple $N$ is very large.

\section{Transferring the short-period density}\label{sec:77}
\subsection{Two elementary polynomials}

Use the Fej\'er density $F_m(s)=m^{-1}|\sum_{a=0}^{m-1}e^{2\pi i a s}|^2$ on the unit circle. It is nonnegative, has integral one and degree less than $m$. For $0<w\le1/2$ its mass on $\|s\|>w$ is at most $1/(m w)$ by $F_m(s)\le 1/(4m\|s\|^2)$. In particular for integer $n$ sufficiently large there is a real trigonometric polynomial $H$ of degree at most $n^{12}$ with
\[
{\bf1}_{\{\|s\|\le1/n\}}
        \le H(s)\le {\bf1}_{\{\|s\|\le R'\}}+n^{-6},\qquad
                 R'=1/n+1/(8n^2). \tag{1}
\]
Convolve the indicator of radius $1/n+1/(16n^2)$ with $F_{n^{12}}$ and add $16n^{-10}$. This comparison includes the boundaries.

For any probability law of $Y$ modulo $L_0$ in $d$ coordinates, add an independent vector $\theta$ with entries $L_0 s$ for independent $s$ of density $F_m$ represented in $[-1/2,1/2)$. The law of $Y+\theta$ on this torus has a nonnegative polynomial density $P$ relative to normalized Lebesgue measure. It is supported in \emph{frequency} on the characters $e^{2\pi i h\cdot x/L_0}$ with $\max_j|h_j|<m$. For $0<\lambda'<L_0/2$ choose
\[
m=\lceil n^6 d L_0/\lambda'\rceil. \tag{2}
\]
Then $\Pr\{|\theta|>\lambda'\}\le n^{-6}$ in maximum norm. For an integer multiple $L$ of $L_0$, if $Y$ on the larger torus has a law invariant under each coordinate shift by $L_0$, the law after adding $\theta$ has the very same periodic density $P$ there. Indeed the invariance gives the uniform lift on the finite fibres, before and after adding the noise.

\subsection{A transfer identity}

Let $c\in\mathbb Z^d$, and let $v_i$ be positive integers. Take $L_0$ a positive integer, and a set $J$ with $v_i=u_i\cdot c$ for $i\in J$ and rational vector $u_i$. Write $u_i=a_i/q_i$ in least terms. Let $L$ be any common multiple of $L_0$ and the $q_i$. Throughout these tests take $h\in\mathbb Z^d$, $b\in\mathbb Z$. Assume

\par\noindent(i) the only $h\in\mathbb Z^d$, $|h|<m$, with $h\cdot c=0$ is zero;
\par\noindent(ii) for every $i\in J$, $|h|<m$, and $|b|\le n^{12}$ integral, $(q_i h+b L_0 a_i)\cdot c=0$ implies $q_i h+b L_0 a_i=0$;
\par\noindent(iii) for $i\notin J$, $|h|<m$, $0<|b|\le n^{12}$ integral, one has $h\cdot c+b L_0 v_i\ne0$.

Write $\mathbb E_t,\mathbb E_x,\mathbb E_s$ for uniform averages on $[0,L_0]$, $[0,L]^d$ and $[0,1]$ respectively. For any polynomial density $P$ as above we have $\mathbb E_t P(tc)=1$ and
\[
\mathbb E_t P(tc) H(tv_i)=
 \begin{cases}
   \mathbb E_x P(x)H(u_i\cdot x),&i\in J,\\
   \mathbb E_s H(s),&i\notin J.
 \end{cases} \tag{3}
\]
Indeed the time average of a character pair survives exactly for $h\cdot c + b L_0 v_i=0$. For $i\in J$ this is equivalent to $h/L_0+b u_i=0$, exactly the condition for survival in the $x$ average since $L$ is a period. Outside $J$ only the two zero indices survive. The case of the density alone uses assumption (i).

\subsection{Using the window}

Use the data of \sect{76}, with $r>0$. Put $L=QN$, so every $q_i$ divides $L$, and take $Y=x_0+y+Qj$. Its law modulo $L$ has the stated invariance since the conditions on $j$ only use residues modulo $A=L_0/Q$. Apply (2). When assumptions (i)--(iii) hold, sum (3) and use (1) and \sect{76} (5), obtaining
\[
\mathbb E_t P(tc)\sum_i {\bf1}_{\{\|tv_i\|\le1/n\}}
               \le 1-\xi+n^{-5}<1 .
\]
Thus at some actual time all distances are \emph{strictly} above $1/n$. Reducing the time modulo one is valid since all $v_i$ are integers.

When $r=0$ and there exists $x_0$ with all $\|u_i\cdot x_0\|\ge1/(n-1)$ we can still apply the argument. Again use $\lambda'=1/(16dn^2T)$. Take $Y=x_0$ modulo $L_0$ with $L=L_0$, since $Q u_i$ is integral. Except on a set of probability at most $n^{-6}$ we have $|u_i\cdot\theta|\le dT\lambda'=1/(16n^2)$ for every label. The right side of the summed bound can then be replaced by $2n^{-5}$. In this case we need no avoiding hyperplanes.

In either use \emph{the scale $m$ depends only on $n,d,L_0,T$}. In particular there is no factor from the least common multiple of the unconditioned orders. No lower estimate on the Haar probability of the simultaneous success set in dimension $d$ enters (3).

\section{Proof of the height bound}\label{sec:78}
\subsection{Local hypotheses}
Write $v=(v_1,\ldots,v_k)$ and $B=B(V)$. Assume $M(V)\le 1/n$. We need only the following two consequences of the smaller-count hypothesis.
\par\noindent$\bullet$\enspace For every nonempty proper sublist $W$, some $t$ gives every distance at least $1/(|W|+1)$ on $W$.
\par\noindent$\bullet$\enspace On every rational linear plane of dimension two containing $v$, there exists $x$ with all $\|x_i\|\ge 1/(n-1)$.

Indeed, under the smaller-count hypothesis the first hypothesis holds by definition. For the second, restrict the coordinate forms to the given plane. They are nonzero since the plane contains $v$, and span the two-dimensional dual. Among the rays of these forms and their negatives choose consecutive distinct rays. The angle is strictly between $0$ and $\pi$ by symmetry and spanning. The sum of the corresponding signed forms points strictly inside the angle and is proportional to no coordinate form. Its kernel gives a rational line on which all coordinates are nonzero and two agree up to sign. The absolute coordinates of an integral generator therefore have at most $k-1$ different values. The smaller count bound gives the required point of the plane.

\subsection{From a majority to rank one}

Assume the two hypotheses and $M(V)\le1/n$. Fix $0<\xi<1/4$. Suppose at least $(1/2+\xi)n$ entries have representations
\[
v_i=z_i\cdot c,\qquad z_i\in\mathbb Z^d,\quad
    |z_i|\le T_0,\qquad c\in\mathbb Q^d,\quad 1\le d\le n, \tag{1}
\]
where $T_0\ge1$ and $|\,\cdot\,|$ on vectors is maximum norm. For $n$ sufficiently large in terms of $\xi$, the conclusion is
\[
\log B\le O_{\xi,d}\big(n+\log T_0\big). \tag{2}
\]
The intended use is with bounded $d$. The proof below also specifies the dependence through a recurrence.

For every positive integer $a$, the map $t\mapsto at\bmod1$ is onto, so $M(aV)=M(V)$ with the very same radius and the same statement holds on each sublist. Also $B(aV)=B(V)$ and $av$ and $v$ span the same line. At a step of the proof multiply $c,v$ by the same positive integer if necessary to make $c$ integral. This leaves every hypothesis and $B$ unchanged since a positive integral dilation preserves the full time orbit on the torus and the rational planes containing the velocity vector. Let
\[
S=T_0\exp(C_\xi n\log(2d))
\]
for a sufficiently large fixed $C_\xi$. In \sect{76} and \sect{77} the bounds $T,L_0, m,n^{12}L_0\le S$ all hold with this choice by (2) of \sect{77} and the choices of $T,\lambda',L_0$ in \sect{76}. Importantly, their upper bounds apply to every possible input $J$ of at most $k$ labels containing the indicated majority.

If there is a nonzero integer relation $h\cdot c=0$ with $|h|\le 2S^2$, choose $j$ with $h_j\ne0$. Replace $c$ by the remaining entries divided by $|h_j|$. Every $z_i$ in (1) is replaced by the integer vector on the other coordinates with entries
\[
|h_j| z_{i,\ell}
              -\operatorname{sgn}(h_j)h_\ell z_{i,j}.
\]
Thus we can restart with $d-1$ and $T_0$ replaced by $4S^2 T_0$. A nonempty majority of positive entries excludes descent to zero dimensions. Consequently after at most $d-1$ restarts we have no relation up to $2S^2$ with the current parameters. Each restart costs at most $3\log T_0 + 2C_\xi n\log(2d)+\log4$ as the new log height.

At this last step take $J$ to be \emph{all} labels admitting a rational expression $v_i=u_i\cdot c$ with numerator in maximum norm and positive denominator at most $S$. Fix one such expression in least terms per label, using (1) for the indicated majority. They are in fact unique in this range by the relation bound. Hypothesis (1) of \sect{76} follows by taking $x_0=t c$ for the successful time of the proper sublist. Now all three tests of \sect{77} hold:

\par\noindent$\bullet$\enspace the base has no nonzero relation below $m$;
\par\noindent$\bullet$\enspace each tested vector $q_i h+b L_0 a_i$ has maximum norm at most $S^2+S^2$;
\par\noindent$\bullet$\enspace any tested relation for a label outside $J$ would give a representation with numerator at most $m$ and denominator at most $n^{12}L_0$, contradicting its omission.

If $r>0$ in \sect{76}, then \sect{77} gives $M(V)>1/n$, a contradiction. Hence all entries are represented by the integral matrix with rows $Q u_i$ of norm at most $QT$. Its image in $\mathbb R^k$ contains $v$. If its rank is at least two, this image contains a rational plane through $v$ and the second smaller-instance hypothesis gives a point $x$ in this plane. If $x=(Q u_i\cdot y)_i$, take $x_0=Qy$ to obtain the point required in the $r=0$ case of \sect{77}, again a contradiction.

Therefore the matrix has rank one. Any nonzero column is an integral multiple of the primitive vector of $V$ because it is integral and parallel to $v$. It follows that $B\le QT\le S^2$. To make the dependence explicit, let $d_0$ be the initial dimension and write $x_j$ for the logarithm of the coefficient bound after $j$ restarts. With $T_j$ the current bound, $d_j$ the current dimension and $S_j=T_j\exp(C_\xi n\log(2d_j))$, the restart uses
\[
 T_{j+1}=4 S_j^2 T_j=4T_j^3\exp(2C_\xi n\log(2d_j)),\qquad d_{j+1}=d_j-1.
\]
Taking logarithms gives $x_{j+1}\le 3x_j+A$, with $A=2C_\xi n\log(2d_0)+\log 4$. Hence $x_j\le 3^jx_0+(3^j-1)A/2$ for $j<d_0$. The factor $3^{d_0}$ is independent of $n$ for each fixed initial dimension. In the application, Proposition~\ref{p:core} supplies an absolute upper bound on that dimension, so the implied constants can be maximized over a fixed finite set. This proves (2) and Proposition~\ref{p:lift}.

\subsection{Completion of the proof}
Suppose Theorem~\ref{th:main} fails. We can then choose lists satisfying its hypotheses and $M(V)\le1/n$ with $\log B/n\to\infty$.
For bounded $n$, $k=1$ has $B=1$. For $k\ge2$ one has $B\le(n(n-1)/2)^{n-2}$ by the following projection argument. For completeness make $v$ primitive, put $v_k=B$ and project by $\pi(x)_i=x_i-v_i x_k/B$ for $i<k$. The projected integer lattice has determinant $1/B$ since the extra generator has order $B$ modulo $\mathbb Z^{k-1}$. There is a nonzero lattice vector $w$ of maximum norm at most $B^{-1/(k-1)}$ by volume pigeonhole on a cube and discreteness. The plane $\pi^{-1}(\mathbb R w)$ gives distances at least $1/(n-1)$ at some $x$. Choose $z\in\mathbb Z^k$ with $\pi z$ a nearest integer multiple of $w$ to $\pi x$. Then at $t=(x_k-z_k)/B$, the entries $tv_i$ differ from $x_i-z_i$ by at most $|w|/2$, which would give all distances strictly above $1/n$ if $B$ exceeded the bound. Thus for each fixed $n$ the ratio $\log B/n$ is bounded uniformly over all admissible lists.

Consequently $n\to\infty$ along the chosen sequence. Since $g_n(V)=0$, Proposition~\ref{p:core} supplies a majority with fixed $\xi$, bounded dimension and $\log T_0=o(n)$. Proposition~\ref{p:lift} now gives $\log B=O(n)$, a contradiction. This proves Theorem~\ref{th:main}.\hfill$\square$

\section*{Author contribution and use of AI}
Zhonghan Wang directed the research, set the objectives and verification criteria, and checked the entire argument and results. The author has read and understands the paper and takes responsibility for it. OpenAI Codex assisted with mathematical derivations, proof checks and literature verification, and drafted most of the text.

Gemini reviewed an earlier draft. A separate Gemini Neon session in Antigravity independently reviewed the revised mathematical manuscript.

\end{document}